%% file: One-Token-Tomography.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,graphicx,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={One token from each teacher},
pdfsubject={Identifiability, prediction and sharp rates for mixtures of categorical distributions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\kl}{\operatorname{kl}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Unif}{\operatorname{Unif}}

\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\newcommand{\Dkl}{D_{\mathrm{KL}}}

\newcommand{\cat}{\operatorname{Cat}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries One token from each teacher\par}
\vspace{.45em}
{\large How the sampling rule determines which joint predictions can be learned\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\newcommand{\smp}{\Delta_{k-1}}
\newcommand{\ccs}{\mathcal C_s}
\newcommand{\Dks}{D(k,s)}
\newcommand{\Nco}{\mathbb N_0}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\perm}{\mathfrak S}
\newcommand{\diff}{\mathcal A}
\newcommand{\inv}{\mathsf I}
\newcommand{\risk}{\mathcal R}
\newcommand{\rank}{\operatorname{rank}}
\begin{abstract}
A fresh, unobserved probability vector generates each training label. Can we predict what several independent responses from the \emph{same} vector would look like? Labels alone determine only the mean. We show that a public interval layout and one fair bit of sampling randomness can suffice. The precise limit for interval samplers is controlled by how many categories the sampler divides into pieces. With ordinary inverse sampling, the full pair law is estimable, but some triple laws remain indistinguishable even given the exact uniform and arbitrary adaptive orders. Allow one category to split and all joint laws through order five become estimable. We give the exact threshold for all alphabet sizes and split budgets, a test for arbitrary continuous targets, and a sharp three-category ambiguity of $1/(2\sqrt3)$ in total variation.
For every identifiable fixed order $r$, the large-sample minimax squared Frobenius risk is $\Theta_r(k^{r-1}/n)$. The lower bound permits any single categorical response and disclosure of the entire independent random seed. The upper bound respects the interval constraint and uses one extra bit. At all sample sizes the exact categorical minimax rate for arbitrary samplers is $\Theta_r(\min\{k^{r-1}/n,n^{-r/(2r-1)}\})$. We determine the additional price of limited splits for triples. With linearly independent latent teachers, one split suffices for projected spectral recovery under a weighted eigenvalue condition. Experiments with frozen language-model distributions expose serious conditioning failures.
\end{abstract}

\section{What is a training observation?}
A service returns one stochastic decision per input. It may use hidden context, a private retrieval, or a randomly selected model. A repeated request would draw new context. What if the intended predictor has to model dependence \emph{within} a context? One example is the chance that a second reviewer with the same information would agree with the first. Another is the distribution of a vote among several conditionally independent draws. Observing many decisions is ordinarily insufficient. A population of fair coins and a uniform mixture of two deterministic coins produce identical records but disagree on the probability of unanimity.

We study what changes when the service also records a bit about how it sampled. This bit is independent of the hidden probabilities, and the distribution of the user-facing token stays exactly the same. The joint distribution of the bit and token depends on the sampling algorithm. That dependence carries statistical information lost when a generative model is specified only by its output probabilities.

\smallhead{Two conclusions.}
First, changing the geometry of the sampler creates sharp distinctions between prediction tasks. Second, for a fixed task that survives this obstruction, a one-bit record can have the same order of squared error as recording all the independent noise used by the best possible one-token sampler. Neither assertion means that an extra draw from the same hidden context would be redundant.

\section{Experiment and main results}
Let $k\ge2$. Each record draws $P\sim\mu$ afresh from an arbitrary Borel law on $\smp=\{p\ge0:\sum_i p_i=1\}$. Before seeing $P$ or the current uniform $U$, choose a public layout. It may depend on previous records and independent design randomness. Label $i$ has one or more intervals of lengths $a_{i\ell}P_i$, where $a_{i\ell}\ge0$ are public and sum to one for each $i$. The finite list of intervals is concatenated in public order. At most $s$ labels may be split between multiple pieces. The recorded label $Y$ is the owner of $U\sim\Unif[0,1]$, generated independently of $P$ and the design. No fragment index is given. Conditional on $P$ the label law is always $\cat(P)$.

A record can also include the exact $U$ or a bit $H$ generated from $U$ with a publicly specified rule and fresh independent coins. We require $\Pp(H=1\mid P,\text{design, past})=1/2$. In particular this holds for the following family, indexed by a public integer $q\ge1$,
\begin{equation}\label{eq:bit}
 \Pp(H=1\mid U=u,q)=\tfrac12(1+u^{q-1}-1/q),\qquad
 Z_q=q(2H-1+1/q).
\end{equation}
Thus $\E[Z_q\mid U=u]=q u^{q-1}$. We also use a simpler bit for pairs. Neither the design nor the mechanism can use $P$ to encode a separate message. A counter or schedule lets the two parties share public settings. Our accounting charges the sampled label and bit, and assumes access to those settings. It is not a bound on total communication without shared design information.

Our order-$r$ target is the array
\[
 T_r(\mu)=\E_\mu P^{\otimes r},\qquad
 (T_r)_{i_1\ldots i_r}=\int p_{i_1}\cdots p_{i_r}\,d\mu(p).
\]
This is the actual joint law in a hypothetical experiment with $r$ conditionally iid labels from one draw of $P$. It differs from the product of $r$ training marginals. It need not describe consecutive tokens of an autoregressive model. By identification we mean that equality of observation laws under every allowed design implies equality of the specified target.

\smallhead{Compute the threshold.}
For $s\ge k-2$ put $\Dks=\infty$. Otherwise let $m=s+1$, $L=\min\{m,\lfloor(k-m)/2\rfloor\}$. Divide $m$ as evenly as possible among $L$ positive integers $t_1,\dots,t_L$. Set
\begin{equation}\label{eq:degree}
  \boxed{\displaystyle \Dks=\sum_{\ell=1}^L \binom{t_\ell+2}{2}.}
\end{equation}
For example, for $k=7,s=2$, the division is $3=2+1$ and $D=6+3=9$. The common shortcut of using just one Vandermonde determinant would give ten.

\begin{theorem}[Which predictions exist?]\label{th:main}
The tensor $T_r$ is identifiable exactly when $r<\Dks$. For each identifiable tensor order a finite set of designs and one fair bit per record suffice. All negative results hold with exact uniforms and adaptive layouts, even for two mutually singular finite populations. The entire law $\mu$ is identifiable with a countable schedule of one-bit experiments exactly when $s\ge k-2$.
\end{theorem}

\begin{table}[t]
\centering\small
\caption{First unidentifiable order $D$. Every order strictly below the entry is identifiable. An infinity denotes all finite orders.}\label{tab:d}
\medskip
\begin{tabular}{c@{\qquad}rrrrrrrrr}\toprule
Splits $s$ / labels $k$&2&3&4&5&6&7&8&9&12\\\midrule
0&$\infty$&3&3&3&3&3&3&3&3\\
1&$\infty$&$\infty$&6&6&6&6&6&6&6\\
2&$\infty$&$\infty$&$\infty$&10&10&9&9&9&9\\
3&$\infty$&$\infty$&$\infty$&$\infty$&15&15&12&12&12\\
4&$\infty$&$\infty$&$\infty$&$\infty$&$\infty$&21&21&16&15\\\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Cost of learning]\label{th:rate}
Let $\risk_{n,r}$ be the minimax expected squared Frobenius error for $T_r$ over all $\mu$, optimizing the designs and estimator, with $n$ independent latent draws. If $r<\Dks$, one-bit interval records achieve
\[
 \risk_{n,r}\le C_r\min\{1,k^{r-1}/n\}.
\]
Even allowing any single $k$-valued response based only on the current $P$, public history and independent coins, with those coins visible and policies adaptive,
\[
 \risk_{n,r}\ge c_r\max\{1/n,\min\{(kn)^{-1/2}, k^{r-1}/n\}\}.
\]
Consequently the rate is sharp for $n\ge k^{2r-1}$. For $r\ge\Dks$, the interval experiment has an error floor strictly positive at fixed $k,s,r$.
\end{theorem}

Proposition~\ref{prop:cost} controls the upper constant by $r^{O(r)}$. Section~\ref{sec:sparse} resolves the all-sample rate under the exact categorical constraint and the extra price of interval sampling through order three. Section~\ref{sec:teachers} avoids storing $k^r$ entries for separated finite mixtures.
\begin{figure}[!b]
\centering\includegraphics[width=\linewidth]{geometry.pdf}
\caption{Left, three equally likely rows per population at $a=1/3$. At every vertical slice the two whole-layout label histograms agree. The split breaks this identity. Black bars mark $H=1$. Center, for $k=7,s=2$ the three marked boxes below row two balance into columns of heights four and three. Right, cubic risk exponents, suppressing constants and logarithms. The arbitrary and categorical curves meet at $n=k^5$.}
\end{figure}

\section{A visible obstruction with three labels}\label{sec:three}
Take $P$ uniformly over the three cyclic permutations of $(0,a,1-a)$ in population $+$, and of $(0,1-a,a)$ in population $-$, where $0<a<1/2$. Each coordinate has the same distribution in the two populations. With no splits, a cut is a single mass or the complement of a single mass. At each $u$ the chance of a label is the difference of two endpoint tail probabilities. Thus even with all orders and exact uniforms the two experiments coincide.

\begin{proposition}\label{prop:sharp}
For three labels and no splits, the largest possible total variation between indistinguishable $T_3$ laws is $1/(2\sqrt3)$.
\end{proposition}
\begin{proof}
The single-coordinate distributions are observable by placing each label first. All pair moments follow by expanding $(1-P_i)^2$. Write $D_{ijk}$ for the entrywise difference of two compatible triple laws. The diagonal $D_{iii}$ is zero. The column sums $D_{iij}+D_{ii\ell}=0$ for distinct $i,j,\ell$ follow by marginalizing. Also $D_{iij}+D_{ijj}=0$ by expanding $(P_i+P_j)^3$. Hence $D_{123}=0$ and the six ordered values $D_{iij}$ alternate in sign with common magnitude $b$. Expanding $V(p)=(p_1-p_2)(p_2-p_3)(p_3-p_1)$ shows $|\Delta\E V|=6b$. The total variation equals $9b$ since each repeated-index pattern occurs three times.

The maximum of $|V|$ has smallest coordinate zero. Otherwise subtract the minimum and renormalize to enlarge every nonzero difference. On this edge maximize $a(1-a)(1-2a)$ over $[0,1/2]$. The maximizer $(3-\sqrt3)/6$ gives $1/(6\sqrt3)$. Thus $9b\le3\max |V|$. The two permutation populations at the maximizer attain equality.
\end{proof}

\smallhead{One split resolves the ambiguity.}
Choose $a=1/3$. Use the layout $(1/2\text{ of }1,\ 2,\ 3,\ 1/2\text{ of }1)$ and set $H=1$ on $[0,1/6)\cup[1/3,2/3)$. This fixed bit is fair. Table~\ref{tab:bit} gives every joint probability. The one-record TV is $2/9$ both for this bit and for the exact $U$. Several records distinguish them differently. For $32$ independent records, equal-prior optimal testing error is $0.05049$ with the bit and $0.01302$ with exact $U$, versus $0.5$ under every unsplit policy. Direct triples of labels at the same number of latent draws give $0.05774$ on this particular test. These are exact finite sums for two specified laws with different observation costs.

\begin{table}[t]
\centering\small
\caption{A split experiment. Left, probabilities in units of $1/18$. Right, equal-prior optimal testing error. The direct arm uses three labels per latent draw.}\label{tab:bit}
\medskip
\begin{tabular}{cc@{\quad}rrr}\toprule
Law&Bit&$Y=1$&$Y=2$&$Y=3$\\\midrule
$+$&1&2&3&4\\
$-$&1&2&5&2\\
$+$&0&4&3&2\\
$-$&0&4&1&4\\\bottomrule
\end{tabular}\hspace{1.8em}
\begin{tabular}{r@{\quad}rrr}\toprule
$n$&Split bit&Split $U$&Direct\\\midrule
1&.3889&.3889&.3889\\
4&.2796&.2506&.2915\\
16&.1227&.0651&.1333\\
32&.0505&.0130&.0577\\\bottomrule
\end{tabular}
\end{table}

\section{From token records to projections}\label{sec:equiv}
Write $\ccs=\{c\in[0,1]^k:\#\{i:0<c_i<1\}\le s\}$. A cut with cumulative coefficients $c$ is located at $c^\top P$.

\begin{lemma}[Observation equivalence]\label{lem:equiv}
Equality of observation laws is equivalent to equality of the scalar distributions of $c^\top P$ for every $c\in\ccs$. This equivalence holds for exact uniforms and for the family of bits~\eqref{eq:bit}. Each projected moment of order $q$ is a finite linear combination of expectations of bounded one-bit statistics using index $q$.
\end{lemma}
\begin{proof}
Conditional on $U=u$, the probability of each piece is the difference of the endpoint tails at $u$. Add these differences for pieces of the same label. This uses only separate distributions of endpoints. If these agree, every one-step kernel agrees, so induction gives equality even for adaptive designs.

For the reverse direction, fix the set $F$ of fractional indices with weights $w_i$ and let $J$ be the set with coefficient one. Put $S=\sum_{i\in F} w_iP_i$. Place the indicated portions of $F$ first, then all labels in $J$, then everything else. Integration over the actual uniform gives
\begin{equation}\label{eq:inc}
 \E[Z_q\ind_{\{Y\in J\}}\mid P]=(S+P(J))^q-S^q .
\end{equation}
The first pieces alone need not form an observable event. To obtain $\E S^q$, for each $b\in F$ use separate layouts with $J'=\{b\}$ and first pieces $z_i$ of $i\in F\setminus\{b\}$. As a polynomial in $z$, the expectation of~\eqref{eq:inc} has coefficient at $z^\alpha$, $|\alpha|<q$,
\[
 \frac{q!}{(q-|\alpha|)!\prod_i\alpha_i!}
 \E\Big[P_b^{q-|\alpha|}\prod_i P_i^{\alpha_i}\Big].
\]
Finite interpolation on a product grid recovers every such coefficient. Each term in $S^q$ has a positive exponent somewhere, so is covered. The case $F=\varnothing$ is immediate. All moments determine a law on $[0,1]$ by polynomial approximation. Exact uniforms can replace the bit by its conditional mean.
\end{proof}

Rational interpolation points make the designs countable. A schedule revisiting each setting infinitely often suffices for population identification. Alternatively a setting can name a nonempty subset of binary digits of $U$ and record their parity. Each bit is fair. Taking all settings up to digit $b$, the Walsh transform recovers the joint probabilities of the label and the $2^b$ dyadic cells, including the constant coefficient from label counts. Refining $b$ recovers the law with $U$. This alternative is not used in our risk bound. One fixed finite menu of bit experiments cannot identify arbitrary laws. Finitely many expected cell probabilities have a nonzero signed dependence on a sufficiently large finite support, including the normalization constraint.

\section{The degree at which prediction fails}\label{sec:degree}
For any two laws let $f_r(x)=\int (x^\top p)^r\,d(\mu-\nu)(p)$. Its coefficients are differences of the order-$r$ moments times positive multinomial factors. If the laws agree then $f_r$ vanishes on $\ccs$. Since affine transformations of each scalar projection are known, $f_r$ also vanishes when all but $s$ coordinates take two common real values. Fix the coordinates assigned to two distinct values. Shift and scale the direction, then extend the exceptional coordinates from the intervening open box by polynomial identity. Take limits for one common value. Denote this union of subspaces by $X_{k,s}$.

\smallhead{Proof idea.}
The repeated coordinate values allowed by a layout force two long rows in its multiplicity diagram. An alternating product vanishes whenever a column collides. The ideal theorem below says these products suffice, turning the first invisible moment into a count of pairs within columns.

\smallhead{Algebraic input.}
We use the Haiman--Woo theorem in the published proof of Murai, Ohsugi and Yanagawa~\cite[Theorem 1.1]{moy}. A partition $\lambda$ of $k$ is a nonincreasing list of row lengths with zeros appended. The orbit type of $x$ lists its coordinate multiplicities. A lower filter of shapes is closed under passing to a shape with every leading partial sum weakly smaller. For a lower filter $\mathcal F$, the real vanishing ideal of all points of types outside $\mathcal F$ is generated by the following products. Fill a diagram of shape in $\mathcal F$ bijectively with the $k$ labels and put
\begin{equation}\label{eq:specht}
 V_{\mathcal B}(x)=\prod_{B\in\mathcal B}\ \prod_{i<j,\ i,j\in B}(x_i-x_j),
\end{equation}
where $\mathcal B$ lists the columns. Signs depend on an irrelevant ordering. This algebraic generation statement is prior work.

\begin{lemma}\label{lem:degree}
The lowest degree of a nonzero polynomial vanishing on $X_{k,s}$ is $\Dks$, with infinity for the zero ideal.
\end{lemma}
\begin{proof}
The lower filter is $\lambda_1+\lambda_2\le k-s-1$. In the empty case $X_{k,s}=\mathbb R^k$. Otherwise the generators in~\eqref{eq:specht} are homogeneous, so their minimum degree is the answer. Mark boxes below row two. At least $m=s+1$ marks are needed. A column with $t>0$ marks costs $\binom{t+2}{2}$, and every marked column uses two unmarked boxes. For a lower bound discard extra marks, ignore unmarked columns and allow at most $\lfloor(k-m)/2\rfloor$ marked columns. A column with $t\ge2$ marks can split into columns of $1$ and $t-1$ marks without increasing cost. Hence we may use $L$ columns. Convexity balances their positive mark counts. Conversely, use those $L$ columns of heights $t_i+2$ and fill the remaining space with singleton columns. This attains~\eqref{eq:degree}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
If $r<D$, Lemma~\ref{lem:degree} forces $f_r=0$. This argument is constructive in finite dimensions. Expand $(a\mathbf1+bc)^\top P=a+bc^\top P$ to powers through $r$. The corresponding homogeneous powers in $p$ span the space of degree-$r$ forms, since an annihilating linear functional would give a polynomial vanishing on $X_{k,s}$. A basis can be selected from finitely many rational settings. Lemma~\ref{lem:equiv} gives the required finite experiment. When $D=\infty$, compactness and polynomial density give identification of $\mu$.

For finite $D$, choose minimizing columns and distinct positive masses summing to one. Permute within each column independently and uniformly, then condition the product of the permutation signs to be $+$ or $-$. The two populations are disjoint. For every $c\in\ccs$ there is a tie within some column, since avoiding ties needs at least $\sum_\ell t_\ell=s+1$ fractional coordinates. Swapping the tied labels preserves $c^\top P$ and exchanges the populations. The swap may depend on $c$. By Lemma~\ref{lem:equiv} this suffices. Yet the expectation of~\eqref{eq:specht} evaluated on $P$ has opposite nonzero signs. Thus $T_D$ differs. All higher tensors differ by marginalization. A two-point squared-error lower bound gives the error floor.
\end{proof}

One can take the distinct masses arbitrarily close to uniform. A sufficiently small smooth perturbation in the zero-sum plane, independent of the population and supported inside both feasibility margins, preserves projection equality and a nonzero contrast by continuity. The loss of information is not caused by zero-probability labels.

\section{Which other questions can be answered?}\label{sec:grid}
The first missing order does not classify individual targets. For example, at $s=0$ every scalar marginal is identified, so $\E\sum_i -P_i\log P_i$ is identified even though some cubic polynomials are not. We give a test for every continuous $g:\smp\to\mathbb R$.

Let $G_N=\{a/N:a\in\Nco^k,\ |a|=N\}$, $N\ge1$. For every diagram allowed in Section~\ref{sec:degree}, multiply its column product $V_{\mathcal B}(z)$ of degree $d\le N$ by each monomial $z^b$ of degree $N-d$. A \emph{move} is the vector of coefficients of this product indexed by $|a|=N$. In each column the exponents $0,\ldots,|B|-1$ are permuted, then the common displacement $b$ is added. The signs are the products of the permutation signs up to one global sign.

\begin{theorem}[Continuous targets]\label{th:grid}
The expectation of $g$ is identified if and only if, on every grid, $\sum_a v_a g(a/N)=0$ for each move $v$. On a fixed grid, the moves span exactly the signed measures invisible to all layouts. For Euclidean $L_g$-Lipschitz $g$, let $A$ be the largest absolute gap in its expectation between indistinguishable populations, and $A_N$ the corresponding maximum on $G_N$. Then
\[
 0\le A-A_N\le 2L_g/\sqrt N.
\]
$A_N$ is a linear program with two probability vectors whose difference belongs to the span of the moves.
\end{theorem}
\begin{proof}
For signed grid weights put $F(z)=\sum_a v_a z^a$. Invisibility means $F(e^{tc_1},\ldots,e^{tc_k})=0$ for all $c\in\ccs,t\in\mathbb R$, by uniqueness of finite exponential sums. By homogeneity we can scale the two common values to any positive pair. For each assignment the exceptional coordinates then range over an open interval between them. Polynomial continuation in these coordinates and the two common values gives vanishing on $X_{k,s}$. The converse is immediate. Apply the homogeneous component of degree $N$ of the Haiman--Woo ideal. This gives exactly the asserted real span. Each nonzero move has total mass zero and equal-mass positive and negative parts which can be normalized to form a witness. No claim of connectivity through nonnegative intermediate measures is needed.

For arbitrary indistinguishable laws draw $A'\mid P\sim\operatorname{Multinomial}(N,P)$ and round to $A'/N$. The conditional exponential transform of $c^\top A'$ is $(\sum_i P_i e^{tc_i})^N$. For $t\ne0$ the coefficient vector is $\mathbf1+(e^t-1)c'$ with $c'\in\ccs$. The rounded populations are still indistinguishable. Furthermore $\E[\|A'/N-P\|_2^2\mid P]=(1-\|P\|_2^2)/N$. Uniform continuity gives convergence of expectations and proves sufficiency. For a Lipschitz function each population incurs at most $L_g/\sqrt N$. Taking the supremum proves the stated bound. The program maximizes the signed gap since the laws can be exchanged.
\end{proof}

The program gives a global diameter over population pairs. It does not compute the range conditional on one observed dataset. At $k=3,s=0$ the grid kernel is also the classical triangular instance of discrete tomography~\cite{hajdu,stolk}. The preservation of indistinguishability under rounding lets us use grid tests for unrestricted laws.

\section{An estimator with dimension controlled by the target order}\label{sec:up}
Finite matrix inversion proves identification. It gives no useful dependence on $k$. We next prove the upper bound of Theorem~\ref{th:rate}. The key is to spend rare splits on repeated indices. They are fewer in the tensor, so their larger individual variances can be afforded.

If $k\le 2r$, there are only finitely many relevant pairs $(k,\min\{s,k\})$ at fixed $r$. Use a finite design from Theorem~\ref{th:main}, sampling its settings with positive probabilities and dividing the corresponding linear reconstruction weights by those probabilities. The single-record second moment is bounded by a constant depending only on $r$. Hence suppose $k>2r$. The condition $r<D$ then implies $r<3(s+1)$. Indeed if $3(s+1)\le r$, disjoint triples fit and have total degree $3(s+1)$.

\subsection{Recovering just the monomials with a given support}
Fix a set $J$ of $h\le r$ distinct labels. Write $d=r-h$ and $b=\min(s,d)$. For a positive vector $c\in(0,1]^J$ with at most $b$ fractional entries and at least one entry equal to one define
\begin{equation}\label{eq:g}
 G_c(p)=\sum_{A\subseteq J}(-1)^{h-|A|}\left(\sum_{j\in A}c_jp_j\right)^r
 =\sum_{\substack{|\alpha|=r\\\supp\alpha=J}}\binom r\alpha c^\alpha p^\alpha.
\end{equation}
The equality is inclusion-exclusion. For each $(r,h,b)$ take a fixed list of probes, relabeled for different $J$.

\begin{lemma}\label{lem:support}
There is a finite list such that these $G_c$ span every degree-$r$ monomial with support exactly $J$. The list and the absolute coefficients in an inverse depend only on $r,h,b$.
\end{lemma}
\begin{proof}
A nonzero annihilating functional would give a nonzero homogeneous polynomial in $c$ divisible by $\prod_{j\in J}c_j$. Divide out that product to get degree $d$. The result vanishes whenever all but $b$ coordinates are equal. Indeed set the common value to one, continue the other coordinates from $(0,1)$ by polynomial identity and use homogeneity and closure. For $b\ge h-1$ this already gives the zero polynomial.

Otherwise the Haiman--Woo filter now has $\lambda_1\le h-b-1$. Every generating shape has at least $b+1$ boxes below the first row. Its degree $a$, the sum of $\binom{u}{2}$ over column heights $u$, satisfies
\[
 a\ge b+1,\qquad h+a\ge 3(b+1).
\]
Indeed $\binom{u}{2}\ge u-1$ and $u+\binom{u}{2}\ge3(u-1)$ for every positive integer $u$. Thus $d\ge b+1$ excludes $b=d$, and $r=h+d\ge3(b+1)$ excludes $b=s$. This proves spanning. Choose a finite rational basis by density and invert it.
\end{proof}

\subsection{One random layout for all the supports}
Use the following design, independent of $P$. Retain the public design coins, including the priorities and template assignment even if not inferable from the layout. Alternatively average the estimator over those coins conditional on the actual layout and bit rule. The layout takes only finitely many values. Given it, these coins are independent of the teacher and recording noise. Averaging thus preserves unbiasedness and cannot increase variance.

\begin{enumerate}
\item Choose an integer $e$ uniformly from $0$ through $\min(s,r-1)$. Select a uniform $e$-set $F$ of labels and a tuple of fractional values from the finite templates for this $e$, with positive probabilities bounded below in terms of $r$. Include all permutations of the tuple. If there is no template, use an arbitrary tuple in $(0,1)^e$.
\item For each $j\in F$, draw an independent fair $B_j\in\{0,1\}$. Place length $B_jc_jP_j$ of each such label first. Give the other labels independent uniform priorities $T_j$ and put them whole in increasing order. Put all remainders of $F$ last.
\item Observe $Y$ and the bit~\eqref{eq:bit} with $q=r$. No priority, split or bit probability uses the latent vector.
\end{enumerate}

For a particular probe on $J$ let $F_*$ be its fractional indices. Use only settings in the event $E_*$ that $F=F_*$ and the prescribed values are assigned, before drawing the $B_j$'s. Its probability $\rho$ is at least $c_r k^{-e}$ for $e=|F_*|$. Fix $i\in J\setminus F_*$ and let $t=T_i$. There is a bounded function $K_r$ supported on $[1/4,3/4]$ such that
\[
 \int_0^1 K_r(t)A(t)\,dt=A(0)\qquad(\deg A\le r).
\]
Solve for a polynomial on that interval using the positive definite Gram matrix of $1,t,\ldots,t^r$, and extend by zero.

Take the following statistic to be zero off $E_*$ or outside the support of $K_r$,
\begin{equation}\label{eq:est}
 \widehat G_c=
 \frac{\ind_{E_*}}{\rho}K_r(t)Z_r\ind_{\{Y=i\}}
 \prod_{j\in F_*}2(2B_j-1)
 \prod_{j\in J\setminus(F_*\cup\{i\})}
 \left(\frac{\ind_{\{T_j<t\}}}{t}-\frac{\ind_{\{T_j\ge t\}}}{1-t}\right).
\end{equation}

\begin{lemma}\label{lem:var}
Conditionally on $P=p$, $\E\widehat G_c=G_c(p)$ and $\E\widehat G_c^2\le C_r k^e p_i$.
\end{lemma}
\begin{proof}
On the matched setting, the first expectation to take is over $U,H$. If the left endpoint of whole label $i$ is $L$, the result for $Z_r\ind_{\{Y=i\}}$ is $(L+p_i)^r-L^r$. This is the difference in index $i$ of~\eqref{eq:g}. Given $t$, the other whole labels precede $i$ independently with probability $t$. The two products in~\eqref{eq:est} take signed differences in all remaining target indices, cancelling their assignment probabilities. The only extra term inside each power is $\sum_{j\notin J}p_j\ind_{\{T_j<t\}}$. Averaging over these priorities gives a polynomial in $t$ of degree at most $r$, since each monomial contains at most $r$ distinct indicators. Its value at zero is exactly~\eqref{eq:g}. Integration against $K_r$ extracts that value and the setting weight cancels $\rho$.

On the support, all factors except $\rho^{-1}$ are bounded by constants depending only on $r$. Conditional on any full layout, $\Pp(Y=i\mid p)=p_i$. Thus the second moment bound follows from $\rho^{-2}\rho p_i$ times a constant.
\end{proof}

Apply the fixed inverse of Lemma~\ref{lem:support} to all entries with support $J$. A single ordered entry has second moment at most $C_r k^{r-h}\sum_{i\in J}p_i$ since $e\le r-h$. Each support occurs at most $h^r$ times and $\sum_{|J|=h}\sum_{i\in J}p_i=\binom{k-1}{h-1}$. Summing gives $C_r k^{r-1}$ for the whole array. Average over $n$ independent records to conclude. The zero estimator gives error at most one. Projection onto the probability simplex is also allowed. This proves the claimed upper bound without requiring independence between entries.

\smallhead{A necessary qualification about the bit.}
The bounded-$k$ branch uses a public choice of $q\le r$ in~\eqref{eq:bit}. One cannot in general use just $q=r$. For example $k=6,s=3,r=12$ gives $D=15$. The polynomial
\[
 F(x)=\left(\prod_{j=1}^6 x_j\right)
 \prod_{1\le i<j\le3}(x_i-x_j)
 \prod_{4\le i<j\le6}(x_i-x_j)
\]
vanishes on $\ccs$. Either some coordinate is zero or at least three are one, with two in the same triple. Its gradient vanishes at $\mathbf1$. This gives two populations agreeing on $T_1$ and every permitted degree-12 endpoint measurement. To see realizability, take the uniform density on the simplex and perturb it by $\pm\epsilon h$ where $h$ is a degree-12 polynomial whose moment transform $\int (x^\top p)^{12} h(p)\,dp$ equals $F(x)$, with $dp$ normalized. Such $h$ exists by the positive definite Gram matrix of the degree-12 monomials restricted to the simplex. Their independence follows by homogeneity. The zero value and gradient at $\mathbf1$ ensure normalization and equal first moments. Take $\epsilon$ small for positivity. Every label-bit probability at $q=12$ is determined by the mean and the two endpoint powers for each piece, yet $T_{12}$ differs. This distinction between a single score and a schedule is essential.

\input{nodes}

\section{Why a full random seed cannot improve the rate}\label{sec:low}
The lower bound is a reduction to communication-constrained multinomial estimation~\cite{barnes,acharya}. We give the details to make explicit which randomness the learner may see. Even the requirement that the token have distribution $P$ can be relaxed here.

First restrict $P$ to $e_1,e_2$. Even revealing the latent atom costs $\Omega(1/n)$ in squared risk by testing two Bernoulli parameters $1/2\pm c/\sqrt n$ with a sufficiently small constant $c$ (bounded product KL and Pinsker's inequality). This covers $k\le2r$ up to $r$-dependent factors.

For $k>2r$ use $K=\binom{k}{r}$ atoms $p_S$, uniform on the $r$-element subsets $S$. Their mixing weights are arbitrary. The entry of $T_r$ with the distinct indices of $S$ in increasing order is exactly $w_S/r^r$. Thus a squared-error lower bound for learning $w$ transfers with a factor $r^{-2r}$. The largest possible disclosure of the independent coins leaves a single $k$-way message about the fresh atom. Condition on that tape and the past. Write $W(y\mid j)$ for the resulting channel from atom $j$. The channel is fixed when comparing conditional distributions at the same history. It may change arbitrarily between successive histories.

Take $2m\le K$ atoms in pairs with weights $(1\pm\theta_j a)/(2m)$, where the two signs in a pair are opposite, $\theta_j\in\{-1,1\}$ and $0<a\le1/2$. For a flip of coordinate $j$, the output probabilities differ by $\pm(a/m)[W(y\mid 2j-1)-W(y\mid 2j)]$ and each is at least $(4m)^{-1}\sum_{\ell\le2m}W(y\mid\ell)$. Bounding KL by chi-square and summing over flips gives
\[
 \sum_{j=1}^m \kl(Q_\theta\|Q_{\theta^{(j)}})
 \le \frac{4a^2}{m}\sum_y
 \frac{\sum_j (W(y\mid 2j-1)-W(y\mid 2j))^2}
 {\sum_{\ell\le2m}W(y\mid\ell)}
 \le \frac{4a^2k}{m},
\]
with zero ratios at impossible messages. The final step uses $(u-v)^2\le u+v$ on $[0,1]^2$. Chain rule, averaging uniformly over signs and dividing by $m$ bound mean neighboring transcript KL by $4na^2k/m^2$. Choose $a=c\min(1,m/\sqrt{nk})$ for a small absolute $c$. Pinsker and binary testing give at least a constant fraction of sign errors on average. A misordered pair costs at least $a^2/(2m^2)$ in squared error. Taking
$m=\min(\lfloor K/2\rfloor,\lfloor\sqrt{nk}\rfloor)$
gives $\Omega(\min\{K/(nk),1/\sqrt{nk}\})$. Since $K\asymp_r k^r$, this proves Theorem~\ref{th:rate}.

\smallhead{A different sampler.}
The information loss beyond $D$ is specific to the allowed layouts. Consider an exponential race with independent $E_j\sim\operatorname{Exp}(1)$ and winner $Y=\arg\min_j E_j/P_j$, taking division by zero as infinity. With the full vector visible one can recover every order by a direct estimator. This also illustrates the gap between population recovery and generating an actual group of labels.

\begin{proposition}[Race estimator]
For an ordered entry starting with $i$ let $\alpha_j$ count occurrences of $j$ in the remaining $r-1$ positions. Set $h_0(x)=1$ and $h_a(x)=x^a-ax^{a-1}$ for $a\ge1$. An unbiased estimator with total second moment at most $C_r k^{r-1}$ is given entrywise by
\[
 \frac{\ind_{\{Y=i\}}}{(r-1)!} E_i^{\alpha_i}\prod_{j\ne i}h_{\alpha_j}(E_j).
\]
\end{proposition}
\begin{proof}
Condition on $P=p$ and winner $i$. By exponential competing risks and memorylessness the first arrival time $T$ is a unit exponential, $E_i=p_iT$, and $E_j=p_jT+Z_j$ with fresh independent unit exponentials $Z_j$ for $j\ne i$. This holds also at zero nonwinning masses. Integration by parts gives $\E h_a(x+Z_j)=x^a$. Integrate $T^{r-1}$ and use $\Pp(Y=i\mid p)=p_i$. Conditional on the winner, only $k^{r-1}$ entries can be nonzero. Each is a bounded-degree polynomial in at most $r$ such exponential variables with coefficients bounded in terms of $r$, hence has bounded second moment.
\end{proof}

Return now to the constraint $Y\mid P\sim\cat(P)$, essential for the next observation. Even with the full independent seed there is no nonnegative, single-record unbiased estimate of $P^{\otimes 2}$ valid at every $P$. At $P=e_i$ it must have zero off-diagonal entries almost surely on label $i$. Intersect these full-measure seed sets for all $i$. At every other $P$ the same estimator still has zero off-diagonals almost surely, a contradiction. In particular a signed recovery formula cannot be used unchanged to simulate a real pair.

\input{sparse}
\input{experts}

\section{Tests and a predictive experiment}\label{sec:exp}
\smallhead{Algebra and numerical reconstruction.}
We tested 234 choices of $(k,s,r)$ for the dimension of the span of powers of the projected directions after centering at the last coordinate. The first rank defects all agree with~\eqref{eq:degree}. For $(7,2),(8,3),(9,4)$ the first defective degrees were $9,12,16$ with nullities $14,14,42$. The checks use lower rank certificates together with independent annihilators or direct symbolic arguments. The archive includes 28 finite population pairs. Separate integer checks of the minimal-order design covered $k=2,\ldots,128$, including all 349,504 edge coefficients across those sizes.

A rational check of~\eqref{eq:est} integrated the bit, presence indicators, priorities and two extra nuisance labels. It recovered 254 monomials across 35 combinations of order and support size, using one test vector per combination, orders $2$ through $8$ and $s=\lfloor r/3\rfloor$. The largest absolute row sum of any chosen inverse exceeded $10^5$. This is evidence about those particular bases and a warning against interpreting identification as numerical stability.

\smallhead{Fitted text teacher.}
The numerical prediction question is whether the one-bit observation helps when $\mu$ is unknown. We used a smoothed frequency model on mathematical text. A label is the high or low four-bit part of a byte, giving 16 named alternatives. The population mixes 27,532 fine-history distributions by first selecting one of 384 coarse contexts uniformly and then a fine history by its training frequency in that context. For each record the history is redrawn independently. The learner sees no context or probabilities. The exact risk is evaluated on new draws from this fitted population. This is a controlled supervision experiment, not language modeling on unseen documents.

The test input is a single label $i$. The target distribution for a second response from the same hidden teacher is $M_{ij}/m_i$. The score is excess log loss in nats, $\sum_i m_i\Dkl(M_{i\cdot}/m_i\|\widehat T_{i\cdot})$. The population pair law and the product of its marginals have TV distance $0.59675$ despite inducing identical training labels in the absence of the bit. Our blind controls include copying, since that dependence can be guessed without seeing training pairs.

\begin{table}[t]
\centering\small
\caption{Mean excess log loss over 12 training trials. Smaller is better. The sample counts refer to the one-label arm. Direct pairs use separate resource matches.}\label{tab:exp}
\medskip
\begin{tabular}{@{}lrrr@{}}\toprule
Channel and estimator &1,024&8,192&65,536\\\midrule
Marginal frequencies &1.13246&1.12584&1.12512\\
Copy with probability $1/2$ &.21592&.21437&.21479\\
Copy with probability $.9$ &.34018&.33888&.33962\\
Copy probability fitted using the bit&.17746&.17254&.17255\\\midrule
One bit, fixed order &.27085&.24836&.32430\\
One bit, cyclic rotations &.20124&.07507&.04681\\
One bit, fresh order &.18482&.06099&.01943\\
Full $U$, integrated bit objective &.13664&.03306&.00924\\\midrule
Pairs, equal token count &.05888&.01261&.00183\\
Pairs, equal label-plus-bit budget &.05164&.01095&.00145\\
Pairs, equal number of latent draws &.03478&.00692&.00094\\\bottomrule
\end{tabular}
\end{table}

\smallhead{Fitting.}
For the main fit, represent unordered pairs by 136 nonnegative weights summing to one. By~\eqref{eq:pair} a reported endpoint given the bit and order has likelihood equal to the sum over compatible weights. Each expectation-maximization iteration distributes records among compatible pairs proportionally to current weights, adds half a count per pair and normalizes. We use uniform initialization and 100 iterations. This relaxed fit does not enforce that the pair matrix is a moment of a simplex-valued vector. The exact-$U$ arm averages the two bit contributions to the objective using weights $U$ and $1-U$. It need not extract all available information. Direct pairs use symmetrized counts with the same smoothing. At four bits per label the payload match gives $\lfloor5n/8\rfloor$ pairs, excluding shared design costs.

\smallhead{Outcomes.}
At 65,536 records the fresh-bit estimator had excess loss $0.01943$ (Monte Carlo SE $0.00064$) and mean conditional TV $0.04021$. Transcript pairing was shared across methods. Errors reflect variation over training trials on one fitted population. At 1,024 records, the bit likelihood's mean loss exceeded that of a fitted copying coefficient by $0.00736$ (paired SE $0.00722$). It won five of twelve trials. This comparison is inconclusive. Genuine pairs won every budget comparison in Table~\ref{tab:exp}. Sending an independent uniform permutation without a shared source would itself cost about $44.25$ bits per record. Cyclic orders require only a counter.

In a post hoc fit with 400 iterations, fresh, cyclic and fixed reached $0.01997$, $0.03468$ and $0.25862$ at the largest budget. We make no convergence claim at 100 iterations. Direct rank inversion from~\eqref{eq:cov} with clipping and smoothing gave $0.14562$. Thus numerical inversion choices matter even at order two. The theorem on squared error does not imply these log-loss results.

\section{Relation to prior work and limitations}
\smallhead{What the learner sees.}
Vandermeulen and Scott~\cite{grouped} study identifying finite mixing laws from genuine groups. Higher-order calibration and second-order risk estimation~\cite{ahd,cio} motivate the need for repeated conditional labels. Our target is a population moment or functional of an unrestricted mixing law. The observation is a single categorical output with independent sampler randomness recorded in a specified way. This intervention requires control of the logging interface. Independent random bits added to a historical label file cannot reproduce it.

The ordinary inverse sampler and the diagonal rank calculation occur in Kuditipudi et al.~\cite{kudi}. Li et al.~\cite{li} study public noise and pivots. Gumbel Distillation~\cite{gd} and K-Forcing~\cite{kf} train predictors using noise coupled to teacher responses. The difference of successive powered cuts also occurs in discrete best-of-$n$ sampling~\cite{bon}. These precedents rule out novelty for exposing a random seed, integrating a single interval, or estimating the average collision probability by a rank identity.

\smallhead{Identification and estimation.}
Projected distributions and their algebraic obstructions are classical~\cite{cw}. Identification through mixed moments in random coefficient models~\cite{hh,allen}, inversion under indirect supervision~\cite{rfl} and discrete tomography~\cite{hajdu,stolk} furnish close precedents. The Haiman--Woo theorem determines the full algebraic ideal. The lower-bound mechanism in Section~\ref{sec:low} is established in distributed estimation. Our contribution is to connect the constraints of the sampler to this algebra, to classify prediction tasks by observable grids, and to match the statistical lower bound throughout the identifiable range in the large-sample regime. The support-dependent split design is needed for that last implication. An arbitrary finite inversion gives no such dimension bound.

\smallhead{What separates the questions.}
The same $\cat(P)$ interface with no logging, one recorded bit, or actual grouped responses gives different experiments. With genuine groups the empirical one-hot tensor has squared risk at most $1/n$. With the bit, the penalty $k^{r-1}$ can remain even when every order is identifiable. The full-seed lower bound assumes that all extra information is independent randomization before seeing the response. It excludes direct encodings of probabilities, a reused hidden state, and separate side channels dependent on $P$. The analysis also does not address estimating a varying law $\mu_x$ without assumptions linking inputs. The unresolved practical problem is to recover a useful structured portion of a large tensor before the full-dimensional asymptotic regime. Optimal constants, conditioning and the full interval small-sample curve at orders above three remain open.

\section*{Reproducibility}
The archive includes the source, teacher population, CPU code, individual trials and exact checks. The saved probability arrays suffice for the downstream tests. Recomputing them requires the specified frozen checkpoint. See the accompanying scripts for conditioning, cyclic contrasts and the independent checks.

\appendix
\section{Learning the pair law with very few settings}\label{sec:pair}
Take $M=T_2$, $m=M\mathbf1$ and no splits. Here use $H=\ind_{\{V<U\}}$ with independent private $V\sim\Unif[0,1]$. This fair bit has conditional expectation $U$ given the uniform, teacher and order. The following statements about this fixed bit use that specific kernel. Write $j\prec i$ for earlier position in the public order $\pi$. Direct integration gives
\begin{align}
 \Pp(Y=i,H=1\mid\pi)&=\tfrac12 M_{ii}+\sum_{j\prec i}M_{ij},\label{eq:pair}\\
 b^\pi_i=\E[(2H-1)\ind_{\{Y=i\}}\mid\pi]&=\sum_{j\prec i}M_{ij}-\sum_{j\succ i}M_{ij}.\nonumber
\end{align}
Conditional on the bit, the label is distributed like the later or earlier endpoint of a genuine pair. Indeed the bit determines which of two iid uniforms is larger. Thus genuine pairs can simulate these records exactly.

\begin{theorem}[Minimum number of public orders]\label{th:orders}
For this bit the smallest number of fixed orders whose population measurements identify $M$ for all $\mu$ is $\lceil k/2\rceil$.
\end{theorem}
\begin{proof}
With $m$ fixed there are $\binom k2$ free off-diagonal entries locally. Use mixtures with positive weights on vertices and on all $(e_i+e_j)/2$, varying midpoint weights and compensating by vertex weights to preserve $m$. Each order gives at most $k-1$ constraints because $b^\pi$ sums to zero. This proves necessity.

For sufficiency label positions $1,\ldots,k$. Run $k$ layers of parallel adjacent swaps alternating the odd edges $(1,2),(3,4),\ldots$ with the even edges $(2,3),(4,5),\ldots$. This standard network~\cite{kiv} reverses the list. A label starting in an odd position travels right, one at an even position travels left, and each waits one layer at a boundary before reversing direction. After $k$ layers its position is $k+1-i$ for starting position $i$. There are exactly $\binom k2$ swaps, so each pair crosses once.

Combine layers in consecutive pairs, retaining a single final layer when $k$ is odd. Query only each group's starting order. Supply the last ending contrast by negating the first. In the intermediate order of a two-layer group the swapped edges form the odd and even edges of one path. The final singleton layer, if present, is a matching. Half the contrast difference across a group gives the signed vertex imbalances of the edges flipped in that group, with weights $M_{ij}$ and known orientations. Removing one edge of this forest and summing imbalances on one side recovers its weight up to the known sign. Recover the diagonal from $m$.
\end{proof}

For centered contrast errors of magnitude at most $\epsilon$ in each coordinate the path decoder can amplify a single off-diagonal error to $\lfloor k/2\rfloor\epsilon$. Sum the half-difference on the smaller side for the upper bound. Opposite centered perturbations on adjacent orders, constant on each side of a most balanced cut, attain it. This concerns arbitrary centered errors. It is not a risk optimality assertion about this minimal list.

\smallhead{Random orders and an off-diagonal correction.}
With uniform random $\pi$, put $R_j=(\operatorname{rank}_\pi(j)-1)/(k-1)$ and $c_k=(k+1)/(12(k-1))$. For $p_i>0$ and $W=U$ or $H$,
\begin{equation}\label{eq:cov}
 \Cov(W,R_j\mid Y=i,P=p)=c_k(\ind_{\{i=j\}}-p_j).
\end{equation}
Given $Y=i,p$, the permutation is uniform and the conditional mean of $W$ given the order is $p_i/2+\sum_{\ell\prec i}p_\ell$. For an indicator $\ind_{\{\ell\prec i\}}$, its covariance with $R_i$ is $\Var(R_i)=c_k$ by conditioning on $R_i$. With $R_\ell$ it is $-c_k$ by the reversed calculation, and with any other rank it is zero by exchangeability. This proves~\eqref{eq:cov} and gives
\[
 M_{ij}=\ind_{\{i=j\}}m_i-
 c_k^{-1}\E[\ind_{\{Y=i\}}(W-1/2)(R_j-1/2)] .
\]
This estimator has aggregate second moment $O(k)$ because a record contributes to just one bounded row.

The diagonal identity for $U$ is already in Kuditipudi et al.~\cite[Lemma B.1]{kudi}. For a fixed different label, Observation B.1 of version 3 there gives the average over all different labels instead. For $p=(1/2,1/3,1/6)$, conditional on $Y=1$ and using the rank of label 2, direct enumeration gives $-1/18$ by~\eqref{eq:cov}, whereas averaging the two off-diagonals gives $-1/24$. Uniformity of another rank given the winner's rank need not persist after conditioning on the sampling uniform. This check concerns that particular identity.

\end{document}

%% file: nodes.tex
\subsection{An explicit inverse below the forbidden degree}
\begin{proposition}\label{prop:cost}
For all identifiable orders the interval upper bound of Theorem~\ref{th:rate} holds with $C_r\le r^{O(r)}$ for $r\ge2$.
\end{proposition}
\begin{proof}
Use the integer simplex. A polynomial of total degree at most $d$ has coefficient at $x^\alpha$, $|\alpha|=d$, equal to its mixed forward difference of index $\alpha$ at any base point, divided by $\prod_i\alpha_i!$. This follows by testing monomials. There are at most $2^d$ terms counting multiplicities. We will recover its required node values without spending a split at every distinct coordinate.

For $k\le2r$, take $F(x)=\E(x^\top P)^r$ at nodes $x\in\mathbb N_0^k$ of sum at most $r$. Thus the ordered entry of counts $\alpha$ is $\Delta^\alpha F(0)/r!$. The two largest classes of equal coordinates cover at least $k-s$ positions. Indeed sort the multiplicities into rows of a partition. The sum of the coordinates is at least the sum of row lengths times their zero-based row indices, by assigning the smallest values to the largest classes. This equals the column cost in Lemma~\ref{lem:degree}. Failure of coverage would force cost at least $D(k,s)>r$. With only one value the node is known. Otherwise translate and rescale the two values to zero and one. The remaining at most $s$ coordinates lie in $[-r,r]$. The binomial expansion reduces evaluation to moments of orders $q\le r$ in these directions. Its absolute coefficient sum is at most $(2r)^r$. Interpolate the exceptional coordinates on $[0,1]$ and use Lemma~\ref{lem:equiv}, including its additional interpolation to reconstruct the fractional contribution. Then take the forward differences at zero and divide by the multinomial factors.

For $k>2r$ apply forward differences at $\mathbf1$ to $G_c/\prod_{j\in J}c_j$ of degree $d$. Writing $G^\circ=G_c/\prod_{j\in J}c_j$, the entry is $(\prod_{j\in J}\alpha_j)\Delta^{\alpha-\mathbf1} G^\circ(\mathbf1)/r!$. At a required node $c=\mathbf1+x$, $|x|\le d$, all but at most $b$ coordinates share a positive common value. If $d=b$ there are at most $b$ nonzeros of $x$. Otherwise $b=s$ and failure would allow at most $h-b-1$ occurrences each of zero and one in $x$, giving $\sum_j c_j\ge3h-3(h-b-1)>r$. If $b\ge h-1$ simply choose a single common position. Normalize that class to one and interpolate the exceptional coordinates on $[1/2,1]$, dividing out the mandatory product there at cost at most $2^b$. Restore the scale by homogeneity at cost at most $(r+1)^d$. All probes leave at least one whole anchor and use at most $\min(s,d)$ splits.

For the bounds in both constructions, tensor products of $r+1$ Chebyshev roots per variable suffice. After mapping to $[-1,1]$, discrete cosine orthogonality bounds each coefficient by $2^{2r}$ times the maximum node value. The expansion has total degree at most $r$. By the recurrence for Chebyshev polynomials, the sum of absolute monomial coefficients of a basis term after either affine map is at most $15^r$. Evaluation at any of our extrapolation points thus costs at most $[15(r+1)]^r$ per term. There are at most $(r+1)^{2r}$ grid points or coefficients per interpolation and only a constant number of nested interpolations. The additional sums over indices, settings, supports in bounded dimension, multinomial coefficients and orders together cost $r^{O(r)}$. Hence one may sample any of the finite lists uniformly and invert its probability at this same order, apart from the displayed $k^e$ second-moment factor of Lemma~\ref{lem:var}.

Finally replace $[1/4,3/4]$ by $I=[\eta,1-\eta]$, $\eta=1/(4r^2)$. With $x(t)=(2t-1)/|I|$ and ordinary Legendre polynomials $L_j$, use the reproducing kernel
\[
 K_r(t)=\frac{\ind_I(t)}{|I|}\sum_{j=0}^r(2j+1)L_j(x(t))L_j(x(0)).
\]
Orthogonality gives the required identity. The integral representation of $L_j$ gives modulus at most one inside $[-1,1]$ and at most $(|x|+\sqrt{x^2-1})^j$ outside. Here $|x(0)|=1+O(r^{-2})$, so $\|K_r\|_\infty=O(r^2)$. Each priority denominator costs at most $4r^2$. Substitution into the variance sum proves the assertion.
\end{proof}

\smallhead{Measured stability.}
For $r=2,\ldots,8$, $h=1,\ldots,r$ we separately tested a redundant design with $b'=\min(\lfloor r/3\rfloor,d,h-1)$ free coordinates, every placement and $d+2$ Chebyshev--Lobatto nodes per free coordinate on $[.001,.999]$. For the matrix with rows $(\binom r\alpha c^\alpha)_\alpha$ on the support, the largest spectral condition number was $10{,}768$ at $(8,4,2)$. The largest absolute row sum of the Moore--Penrose inverse was $29.03$ at $(8,2,1)$. The file \emph{conditioning.csv} contains all 35 cases. This comparison charges extra settings and measures algebraic inversion before the layout variance. It does not establish a similar improvement in sample complexity.

%% file: sparse.tex
\section{Small samples and the price of splitting}\label{sec:sparse}
Two constraints matter. A service may have to return the prescribed categorical law and it may have to implement that law with very few split labels. The first price comes from a smaller active alphabet. The second comes from resolving many different ambiguities with the same limited set of interventions.

\begin{theorem}[Exact output, general sampler]\label{thm:cat}
Fix $r\ge2$. Allow any measurable sampler of conditional law $P$ with the full independent random tape visible. Its minimax squared risk is
\[
 R_{\rm cat}\asymp_r \min\{k^{r-1}/n,n^{-r/(2r-1)}\}.
\]
A fair seed bit and shared independent designs suffice. At $r=2$ even unsplit interval sampling attains this rate.
\end{theorem}

\begin{theorem}[Cubic interval risk]\label{thm:cubic}
For $1\le s\le k$, both one-bit and exact-uniform interval sampling have minimax order
\[
 R_{\rm int}\asymp
 \max\left\{\min\{k^2/n,n^{-3/5}\},\
            \min\{k^2/(sn),(sn)^{-1/2}\}\right\}
\]
for $T_3$, allowing adaptive layouts. One split suffices for identification but costs a factor of order $n^{1/10}$ over general categorical sampling when $k\ge n^{1/4}$. The extra cost disappears for $s\ge n^{1/5}$.
\end{theorem}

\subsection{An active alphabet and an unrestricted message}
Restrict all atoms to the first $b=\min(k,\max(2,\lceil n^{1/(2r-1)}\rceil))$ labels. On a finite family, at almost every fresh tape none of the other labels is available on any atom, conditionally at each history. Apply Section~\ref{sec:low} with $b$ replacing $k$. For $b\le 2r$ use its two-point argument. This proves the categorical lower bound.

Remove the categorical constraint. One may draw a tuple from $P^{\otimes r}$ internally and send its public pairwise-independent hash in $[k]$. For cell mass $w$, the match probability is $w+(1-w)/k$. Subtract $1/k$ and rescale by $k/(k-1)$. Variance per record is at most $4(w+1/k)$. For $L=\log(2k^r n)$ put $a=C(\sqrt{L/(kn)}+L/n)$. Discard estimates below $2a$ and clip to $[0,1]$. Bernstein and a union bound put all errors before thresholding within $a$ on cells of mass at most $4a$ except with probability $O(1/(nk^r))$. Their total squared error on success is $O(a\sum w)$ since cells below $a$ disappear. Above $4a$, thresholding costs at most four times the raw squared error, whose sum there is $O((1+1/(ka))/n)$ in expectation. Thus the risk is $O(1/n+a)$. Together with Section~\ref{sec:low} and the unthresholded hash this gives the unrestricted order up to logarithms. We use standard public hashing~\cite{chenlocal}. A service preserving $P$ cannot spend inactive labels this way.

\subsection{Scores supported on the rarest label}
Let $m_i=\E P_i$. For each nonconstant ordered tuple $a$, choose an anchor $i(a)$ and a different companion $j(a)$ among its labels, using only a marginal pilot and fixed tie rules. Draw independent public signs $\xi_a$. A fair sign $H$ selects a half of the seed. In it use the remaining uniform to sample
\[
 p+\frac H r\sum_a \xi_a p^{\otimes r}_a(e_{i(a)}-e_{j(a)}).
\]
The aggregate mass of tuples containing $i$ is at most $rp_i$, so this is a probability vector. Averaging over $H$ restores $p$ at each design. The bit depends only on the seed. The sampler generally violates the interval constraint. The score $rH\xi_a\ind_{Y=i(a)}$ is unbiased with second moment $r^2m_{i(a)}$. Pairwise independent signs suffice.

On a separate batch use the first label as anchor and the first distinct label as companion. Share a sign $\xi_i$ for all tuples starting with $i$. Then $rH\xi_i\ind_{Y=i}$ has mean $m_i-\E P_i^r$. Subtract from the observed indicator for a diagonal estimate with second moment at most $(1+r)^2m_i$. Anchoring nonconstant tuples at their first index already gives total risk $O_r(k^{r-1}/n)$. For interval pairs or all-distinct entries of any order, use \eqref{eq:est} with $e=0$ and any desired anchor, dividing by $r!$ for distinct entries. For diagonals take $h=1$. These bounded scores also vanish unless the anchor wins.
\subsection{Thresholding at the right marginal scale}
Use fresh batches of size proportional to $n$, changing constants for bounded $n$. Put $v=n^{-1/(2r-1)}$, $b=v^r=\sqrt{v/n}$. Retain labels of empirical frequency at least $b$ in an independent pilot of size $n_0$ and anchor at the empirically rarest label. Except with probability $O_r(b)$ all retained frequencies are within a factor two of truth and all omitted means are at most $2b$. Apply multiplicative Chernoff to at most $4/b$ means above $b/4$. For means in $[b2^{-j-1},b2^{-j})$, $j\ge2$, sum $(e2^{-j})^{n_0 b}$ over at most $2^{j+1}/b$ labels. Project the final tensor onto the simplex or a unit ball for subarrays to bound loss on failure. Omitted cells have mass at most $2b$ and cost at most $2b$ in total squared bias.

Write $u$ for the smallest empirical frequency in a retained tuple. Conditionally on a good pilot the score has second moment at most $C_r u$. For $u\ge v$, summing variances costs $O_r(v^{1-r}/n)=O_r(b)$ by the frequency sum and at most $1/v$ eligible labels. For $2^{-j-1}v\le u<2^{-j}v$, $j\ge0$, use the median of $L_j=\lceil C'_r(1+j)\rceil$ nearly equal group means. Different entries may group the same records differently. By Chebyshev and a union bound over sets of half the groups, for $x\ge1$ and large $C''_r$,
\[
 \Pp(|\widehat w-w|>x a_j)\le(1/(4x))^{L_j},
 \qquad a_j=C_r''\sqrt{(1+j)2^{-j}v/n}.
\]
Only $O_r(\log n)$ scales occur. Discard estimates below $2a_j$. Below mass $a_j$ the expected squared error is at most $w^2+C a_j^2 4^{-L_j}$ by tail integration. Above it the error is $O_r(a_j^2)$ including thresholding. The terms bounded by $O_r(a_jw)$ sum to $O_r(b)$. For the rest sum $C(2^{j+1}/v)^r a_j^2 4^{-L_j}$ over $j$. This is $O_r(b)$ since $v^{-r}b^2=b$. This proves Theorem~\ref{thm:cat} and controls the all-distinct subarray alone.

\subsection{A packing of cyclic ambiguities}
Take three disjoint sets of $q$ labels indexed modulo $q$ and use the $M=q^2$ triples $(a,b,a+b)$ with one label in each set. Each label meets $q$ triples. No pair occurs twice. Reserve half the population for uniformly drawn pure vertices among the $3q$ labels. Each triple has weight $1/(2M)$ and uses the cyclic laws of Section~\ref{sec:three} at parameter $1/3$, mixed in proportions $(1\pm\theta_j\delta)/2$ with one independent sign per triple, $0<\delta\le1/2$.

At a fixed layout a flip affects only the three corresponding outputs by at most $C\delta/M$ each at almost every uniform. If none of these labels is split the effect is zero since other intervals have length zero on this component. Pure vertices ensure conditional probability at least $1/(6q)$ at every active label. At most $sq$ triples can be affected. Thus the mean conditional chi-square bound over flips is at most $C sq^2\delta^2/M^3=Cs\delta^2/M^2$ uniformly in history. Over $n$ records choose $\delta=c\min(1,M/\sqrt{ns})$. The testing argument gives a constant fraction of errors. Each repeated-index coordinate involving the first two vertices of a triple differs by a constant times $\delta/M$, without interference by pair-disjointness. Risk is at least $c'\min(M/(ns),1/M)$. Choose $q=\min(\lfloor k/3\rfloor,\lfloor(ns)^{1/4}\rfloor)$ for $k\ge3$. Together with the categorical converse this suffices, using the parametric bound for $k=2$.
\subsection{Screen pairs before spending the split budget}
Use the original rate if $k\le n^{1/5}$. Otherwise put $S=\min(s,\lfloor n^{1/5}\rfloor)$ and $b=(nS)^{-1/2}$. Diagonal entries cost $O(1/n)$ by the unsplit score. All-distinct triples use the preceding rule at $r=3$. Only $P_i^2P_j$ and $P_iP_j^2$ remain. Apply the same marginal pilot at threshold $n^{-3/5}$.

Order each retained pair so the larger empirical frequency is $w_i$ and the smaller $u=w_j$. Draw $S$ labels with replacement from empirical frequencies. Independently assign each label a fair eligibility coin. The set $F$ contains all drawn eligible labels. The event $i\in F,j\notin F$ has known probability $\rho\ge c\min(1,Sw_i)$ by requiring $j$ ineligible. On this event consider two contrasts with $c'=1/2,1$. Each candidate independently goes to the front with probability $z$, placing fraction $c'$ of its mass there and the rest at the end. The others in $F$ go entirely to the end. Labels outside $F$ are whole in uniform priority order between these blocks. This is one public layout for all pairs.

Use $\ind_{Y=j}Z_3$ times $B_i/z-(1-B_i)/(1-z)$ for the front coin of $i$. At fixed $F,p$ and $T_j=t$, averaging over the seed, priorities and coins gives
\[
 3(c')^2p_i^2p_j+3c'p_i p_j^2+6c'p_i p_j
 \left(z\sum_{h\in F\setminus\{i\}}p_h+
       t\sum_{h\notin F\cup\{j\}}p_h\right).
\]
Integrate against $4-6t$ to evaluate the affine dependence at zero. Draw $z$ uniformly from $1/3,2/3$ and use weights $4,-2$ to evaluate at $z=0$. Divide by $\rho$ on the event and use zero otherwise. The two $c'$ values invert the two coefficients with bounded weights, using equal batches. Both scores have second moment at most $C u/\rho\le C'(u+1/S)$ since $Y$ has the prescribed marginal in every layout.

If $k<(nS)^{1/4}$ estimate every retained pair. The sum of variances costs $O((k+k^2/S)/n)$ by the frequency sum. Here $k/n\le n^{-3/5}$. If $S<s$ the second term is also $O(n^{-3/5})$, otherwise it is the required $k^2/(ns)$.

For larger $k$, pairs with $u\ge1/S$ cost at most $CS/n$ in total variance. For smaller $u$ first screen in a separate unsplit batch with the bounded pair score anchored at $j$. Retain estimates of $a_{ij}=\E P_iP_j$ above $2b$. If $u<b/4$, simply omit since then $a_{ij}\le b/2$. If $a_{ij}\le b$ and $u\ge b/4$, Bernstein gives retention probability at most $2\exp[-c/(S u)]$. There are $O((S2^h)^2)$ pairs at $2^{-h-1}/S\le u<2^{-h}/S$. Thus the expected number of false inclusions is $O(S^2)$, and the other pairs number at most $1/b$ by total mass. Since $S^2\le1/b$, fresh estimation contributes $O(1/(nSb))=O(b)$. If $a_{ij}\le4b$ the cost of dropping is at most $C b a_{ij}$. Otherwise rejection probability is at most $2\exp(-c n S a_{ij}^2)$ by Bernstein since $a_{ij}\le2u$. The expected cost is again at most $C b a_{ij}$. Sum and account for the fixed number of permutations. This proves Theorem~\ref{thm:cubic}.

%% file: experts.tex
\section{From moments to hidden teachers}\label{sec:teachers}
Suppose $P=p_i$ with weight $w_i>0$, $i\le M$. The $k$-vectors $p_i$ are linearly independent. Define $A=[\sqrt{w_i}p_i]_i$. The separation parameter is weighted. Even orthogonal unit vectors can hide a component of mass $1/(2n)$ with probability at least $1/2$ by the union bound. Replacing that component by a previously unused unit vector then changes the target by constant squared distance. Without splitting, the two cyclic populations at $a=1/3$ are different full-rank mixtures with indistinguishable logs. This is a worst-case obstruction. Some individual families can be identified from unsplit observations.

\begin{theorem}[One split per record]\label{th:experts}
Given $M\ge2$ and $0<\lambda\le\lambda_M(AA^\top)$, expected total squared error of the component vectors and weights after a common optimal permutation is at most
\[
 C\min\{M,M^2/(\lambda^3 n)\}
\]
with an exact closest orthogonal cubic fit. Five random symmetric diagonalizations give a polynomial arithmetic alternative with $M^6$ in place of $M^2$. Feedback costs $O(\lambda^{-1}\log(2k))$ bits total. With fixed designs independent of the observations the respective numerators can instead be $kM$ and $kM^5$ without feedback. These are upper bounds.
\end{theorem}
\smallhead{Why the projection is feasible.}
A signed projection of probabilities need not be a categorical distribution. We apply it at the decoder. Only one original label is divided. The projected pair and cubic then permit ordinary spectral identification~\cite{anand}. We give the construction and stability argument here. The supplements \emph{Proof.md} (measurement formulas) and \emph{Stronger.md} (inversion) give all intermediate estimates. The latter improves the older rate in the former.

\begin{proof}
Use separate constant fractions of the records, with a bounded fallback for small $n$. For any fixed orthonormal $k\times d$ matrix $U$ write $u_j=U^\top e_j$. Use a sign $Z=2H-1$ with conditional mean $2v-1$ or $6v^2-6v+1$ at uniform $v$. Both rules give fair bits. We estimate $C=T_2U$ and $G=\E(U^\top P)^{\otimes3}$.

Activate each label independently with probability $1/2$ in the linear rule or $2/3$ in the quadratic rule. Move active labels to the front or back by independent fair signs $R_j$. Set $S=\sum_{\rm active} R_j u_j$, $D=\sum_{\rm active}u_j u_j^\top$. Only for inactive $Y$ return the corresponding score
\[
 4Z e_Y S^\top,\qquad
 \tfrac94 Z\,\mathrm{Sym}[u_Y\otimes(SS^\top-D)]
\]
with $\mathrm{Sym}$ averaging axis permutations. These give the off-diagonal pair and the all-distinct cubic. Indeed shifting the left endpoint of inactive $i$ by the active masses gives signed coefficients $p_ip_j$ and $3p_ip_jp_l$ at $R_j$ and $R_jR_l$ respectively, by integrating the two polynomials. The probabilities of the required activity patterns are $1/4$ and $4/27$. Sign expansion gives $\E\|S\|^2\le d$ and $\E\|S\|^4\le3d^2$.

Choose pivot $j$ with probability $\pi_j=\|u_j\|^2/d$, skipping zeros. Place it first under the linear rule. Then $B=2H\ind_{\{Y=j\}}$ estimates $p_j^2$. Add the scores $B e_j u_j^\top/\pi_j$ and $B u_j^{\otimes3}/\pi_j$ to the respective batches. Under the quadratic rule place fraction $c=0,1/2,1$ of the pivot first with probabilities $1/4,1/2,1/4$, the remainder last. Let $\xi$ equal $-1$ at the middle and $+1$ elsewhere. Add to the cubic
\[
 \frac{4\xi Z}{3\pi_j}
 \big(3\ind_{Y\ne j}\mathrm{Sym}[u_Y\otimes u_j^{\otimes2}]
       +\ind_{Y=j}u_j^{\otimes3}\big).
\]
The second difference selects $p_i p_j^2$ for $i\ne j$. At $i=j$ it gives $p_j^3-p_j^2$ by summing the sign over all outcomes. The linear correction restores the diagonal. The linear pivot scores have second moments at most $4d$ by summing over $p_j$. The final score has norm at most $4d$. Thus the two mean squared errors are $O(d/n)$ and $O(d^2/n)$.

For the pilot retain empirical marginal masses at least $\lambda/8$. There are at most $8/\lambda$ such labels. Outside probability $O(1/(n\lambda^2))$ every mass error is at most $\lambda/8$ by the empirical vector risk. Since $T_2\preceq\mathrm{diag}(\E P)$, omitted rows contribute at most $\lambda/4$ in operator norm to $A^\top A$. Sketch the retained columns of $T_2$ with coordinate $U$, symmetrize their principal submatrix, and pad its top $M$ eigenvectors by zeros to give the final $U$. Error above $\lambda/8$ has probability $O(1/(n\lambda^3))$ by the pair risk. Otherwise $B_0=U^\top T_2U\succeq\lambda I/2$. Transmit the retained list and the ceiling of each leverage probability times the list length. The integers sum to at most twice the length, so stars and bars needs linear bits. Renormalize and invert the actual proposal, losing at most a factor two. All-label sign settings stay unchanged. Alternatively use a full pilot at $U=I_k$ and uniform pivots. Its failure probability is $O(k/(n\lambda^2))$ and the main moment errors sum to $O(kM/n)$ since $\sum_j\|u_j\|^4\le M$.

Whiten each mode of $G$ by $B_0^{-1/2}$. Then $o_i=B_0^{-1/2}U^\top A_i$ are orthonormal,
$L=\sum_i\beta_i o_i^{\otimes3}$ with $\beta_i=w_i^{-1/2}\in[1,\lambda^{-1/2}]$, and $p_i=V\beta_i o_i$ for $V=C B_0^{-1/2}$. If the combined norm error of $C,G$ is $\epsilon<\lambda/4$, use the symmetrized estimate of $B_0$ and obtain
\[
 \|\widehat V-V\|_F=O(\epsilon/\lambda),\qquad
 \|\widehat L-L\|_F=O(\epsilon/\lambda^{3/2}).
\]
Indeed the square-root Sylvester equation gives $\|\widehat B_0^{-1/2} B_0^{1/2}-I\|_F=O(\epsilon/\lambda)$. Change one mode at a time using the unfolding norm $\max_i\beta_i$ and $\|V\|_{\rm op}\le1$. Reject ill-conditioned estimates below $\lambda/4$ and project outputs onto simplices. On larger error events the bounded loss $O(M)$ suffices since $M\lambda\le1$.

For any second bounded orthogonal cubic $L'$ with vectors $q_j$, coefficients $\beta'_j$ and $c_{ij}=o_i^\top q_j$, expansion gives
\[
 \sum_{ij} c_{ij}^2\|\beta_i o_i-\beta'_j q_j\|^2=\|L-L'\|_F^2 .
\]
Squared overlaps are doubly stochastic. Some permutation therefore costs at most the right side. The weight map is 2-Lipschitz on lengths at least one. Lifting adds $O(\epsilon^2/\lambda^3)$ to squared loss by the operator bound on $[\beta'_j q_j]_j$. A closest fit doubles the raw cubic error at most. Averaging including pilot failures proves the first assertion.

For the efficient version diagonalize five independent unit-sphere contractions of $\widehat L$. Fit bounded signed diagonal coefficients in each basis, absorbing signs into the vectors. Select by smallest full tensor residual. For direction $x$ let $a$ be the smallest pairwise gap of $d_i=\beta_i x^\top o_i$ divided pairwise by $\max(\beta_i,\beta_j)$. For each measured eigenvalue $\hat d_j$ choose the nearest $d_i$. For $l\ne i$,
$|d_l-\hat d_j|\ge a\max(\beta_l,\beta_i)/2$. Approximating slice $L[q_j,\cdot,\cdot]$ by $\mathrm{sign}(c_{ij})\beta_i q_j q_j^\top$ costs at most
$2\sum_{l\ne i}\beta_l^2 c_{lj}^2+6\beta_i^2(1-c_{ij}^2)$ in squared error by expansion. Sum over $j$ and use the eigenvector equations. For $E=\widehat L-L$ this bounds the norm error by $O(\|E[x,\cdot,\cdot]\|_F/a)$ before refitting, which adds at most $2\|E\|_F$. The union bound on spherical bands gives $\Pp(a\le u)\le C M^{5/2}u$. Five independent trials give $\E(\max a)^{-4}=O(M^{10})$. The spherical fourth moment gives $\E\|E[x,\cdot,\cdot]\|_F^4\le3\|E\|_F^4/(M(M+2))$ conditional on $E$. Taking the maximum over five in the numerator and applying Cauchy--Schwarz costs $O(M^4)$ in expected squared error. This proves the other assertions.
\end{proof}

\subsection{An observed-data objective and a boundary}
For input $x$, let a network output a mixture of categorical laws $\mu_{\theta,x}$. For layout $D$ and bit kernel $b_H(v)$ equal to the probability of the recorded bit, minimize the sum of
\[
 -\log\int\sum_{\ell:\,\mathrm{owner}(\ell)=Y}
       \int_{L_\ell(p,D)}^{R_\ell(p,D)} b_H(v)\,dv\,d\mu_{\theta,x}(p).
\]
The endpoints are affine in $p$. Under~\eqref{eq:bit} these event probabilities are linear in conditional moments through $q$, which can be obtained by contracting a valid order-$r$ tensor for $q\le r$. The population excess is the conditional observed-law KL averaged over designs and inputs. Hence this is proper for the observation law and identifies the target wherever a spanning schedule has positive conditional support. It gives no distribution-free generalization to unseen covariates.

\begin{proposition}[After-the-fact randomness]
A log produced from the categorical label alone by a fixed stochastic kernel independent of $P$ cannot identify any target separating two laws with equal mean.
\end{proposition}
\begin{proof}
Its event probabilities are affine in $p$. Conditioning on history and iterating gives identical transcripts.
\end{proof}

\subsection{Four frozen experts}
At each of two tasks, mix four SmolLM2-135M softmax rows over 49,152 tokens with weights $(.20,.23,.26,.31)$. Simulate fresh logs under these frozen probabilities. Use a 10\% pilot to select four common labels and ten replications per budget. Fit the observed likelihood over those labels and a contiguous tail, then lift with a regularized cross moment. The unsplit control uses whole placements and different initialization. This tests a practical approximation, including optimization failures. It does not implement the theorem's eigenvalue-aware pilot.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Family and calls & Unsplit & Split & Spectral$^*$ & Oracle mean\\\midrule
Color, 10k & .4461&.6472&.0909&.0903\\
Color, 100k & .1698&.1962&.1393&.0903\\
Passage, 10k & .8443&.4942&.0267&.0263\\
Passage, 100k & .3777&.3022&.0264&.0263\\\bottomrule
\end{tabular}
\end{center}
Entries are mean matched joint squared errors. The oracle duplicates the true marginal with uniform weights. The spectral arm$^*$ falls back to the empirical version. On passages at 100k the mean projected minimum eigenvalue was $1.44\cdot10^{-9}$ versus $2.85\cdot10^{-4}$ for the full weighted matrix. All ten spectral solves failed. The unsplit minus split fit difference was $.0755$ with paired standard error $.0947$. Mean split forward KL with the archived one-percent smoothing was $1.379$ on passages and $1.264$ on colors at 100k. In the controlled cyclic example the same split fit improved mean joint error from $.25648$ to $.00060$ at 100k. The obstruction is real but vocabulary-scale high-accuracy recovery remains unproved.

%% file: One-Token-Tomography.bbl
\begin{thebibliography}{99}\small\setlength{\itemsep}{.5pt}\setlength{\parskip}{0pt}
\bibitem{anand} A. Anandkumar, R. Ge, D. Hsu, S. Kakade and M. Telgarsky. Tensor decompositions for learning latent variable models. \emph{JMLR} 15, 2014. \arx{1210.7559}.
\bibitem{chenlocal} W.-N. Chen, P. Kairouz and A. \"Ozg\"ur. Breaking the dimension dependence in sparse distribution estimation under communication constraints. \arx{2106.08597}.
\bibitem{acharya} J. Acharya, C. L. Canonne, Y. Liu, Z. Sun and H. Tyagi. Interactive inference under information constraints. \arx{2007.10976}, Corollary 5.
\bibitem{ahd} G. Ahdritz, A. Gollakota, P. Gopalan, C. Peale and U. Wieder. Provable uncertainty decomposition via higher-order calibration. \arx{2412.18808}.
\bibitem{allen} R. Allen and J. Rehbeck. Identification of random coefficient latent utility models. \arx{2003.00276}.
\bibitem{barnes} L. P. Barnes, Y. Han and A. \"Ozg\"ur. Lower bounds for learning distributions under communication constraints via Fisher information. \arx{1902.02890}, Corollary 7.
\bibitem{cio} K. Ciosek, B. Rafiee, S. Ghiassian and N. Felicioni. The minimax rate of perturbed second-order calibration. \arx{2605.07808}.
\bibitem{cw} J. A. Cuesta-Albertos, R. Fraiman and T. Ransford. A sharp form of the Cram\'er--Wold theorem. \emph{Journal of Theoretical Probability}, 20, 2007.
\bibitem{bon} L. Gui, C. G\^arbacea and V. Veitch. BoNBoN alignment for large language models and the sweetness of best-of-$n$ sampling. \arx{2406.00832}, Appendix B.2.
\bibitem{hajdu} L. Hajdu and R. Tijdeman. \href{https://math.unideb.hu/sites/default/files/inline-files/disctom8.pdf}{Algebraic aspects of discrete tomography}. \emph{Journal f\"ur die reine und angewandte Mathematik}, 2001.
\bibitem{hh} P. Hermann and H. Holzmann. Bounded support in linear random coefficient models. Identification and variable selection. \arx{2107.03245}.
\bibitem{kiv} I. D. Kivlichan et al. Quantum simulation of electronic structure with linear depth and connectivity. \arx{1711.04789}, Figure 1.
\bibitem{kudi} R. Kuditipudi, J. Thickstun, T. Hashimoto and P. Liang. Robust distortion-free watermarks for language models. \arx{2307.15593v3}, Appendix B.
\bibitem{li} X. Li, F. Ruan, H. Wang, Q. Long and W. J. Su. A statistical framework of watermarks for large language models. Pivot, detection efficiency and optimal rules. \arx{2404.01245}.
\bibitem{moy} S. Murai, H. Ohsugi and K. Yanagawa. A note on the reducedness and Gr\"obner bases of Specht ideals. \emph{Communications in Algebra}, 50, 5430--5434, 2022. \arx{2111.05525}.
\bibitem{rfl} A. Raghunathan, R. Frostig, J. Duchi and P. Liang. Estimation from indirect supervision with linear moments. \arx{1608.03100}.
\bibitem{stolk} A. Stolk and K. J. Batenburg. \href{https://homepages.cwi.nl/~kbatenbu/papers/stolkba_sidma_2010.pdf}{An algebraic framework for discrete tomography}. \emph{SIAM Journal on Discrete Mathematics}, 2010.
\bibitem{kf} Z. Tang et al. K-Forcing. Joint next-$K$-token decoding via push-forward language modeling. \arx{2606.10820}.
\bibitem{grouped} R. A. Vandermeulen and C. D. Scott. On the identifiability of mixture models from grouped samples. \arx{1502.06644}.
\bibitem{gd} C. Zhang, X. Hu, B. Liu and Q. Liu. Gumbel distillation for parallel text generation. \arx{2603.22216}.
\end{thebibliography}
